\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm,mathtools,booktabs,xcolor}
\usepackage[margin=1.15in]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\link}{\mathcal{L}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\ones}{\mathbf 1}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\one}{\mathbf{1}}

\title[Determinantal formula for Sinkhorn limits]{An explicit determinantal formula for Sinkhorn limits of matrices and tensors}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \begin{center}\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}
  \end{center}}
\makeatother

\begin{document}

\begin{abstract}
We give an explicit formula, as a single determinant, for the polynomial satisfied by any entry of the limit obtained by scaling a positive tensor of format $n_1\times\dots\times n_r$ to arbitrary prescribed one-dimensional margins (Sinkhorn--Knopp scaling, Kruithof's method, iterative proportional fitting). The polynomial is the multilinear resultant, on the Segre variety $\PP^{n_1-1}\times\dots\times\PP^{n_r-1}$, of the linear forms expressing the margin conditions. Its degree is the multinomial coefficient $N=\binom{d}{n_1-1,\dots,n_r-1}$ with $d=\sum_k(n_k-1)$, and for generic tensors its roots are the corresponding entries of all complex solutions of the scaling equations. A Sylvester matrix turns this formula into an explicit $N\times N$ generalized eigenvalue problem, whose null vector recovers the whole limit. The leading coefficient is the principal $A$-determinant of the product of simplices, that is, the product of the hyperdeterminants of all faces of the tensor. The constant term is likewise a product of face hyperdeterminants, and the faces avoiding the chosen entry split off as a factor independent of that entry. For matrices we also give a short proof, in Pl\"ucker coordinates, of a diagonal form of the eliminant. For every positive tensor, the limit is the unique root for which the Sylvester matrix has a positive null vector of monomials. Generically, the other roots are the corresponding entries of the solutions of the same scaling equations with complex scaling factors. For tensors with zero entries, the number of solutions is the normalized volume of the polytope of the support divided by a lattice index, the eliminant is the resultant on the toric variety of the support, and the Sylvester matrix is identically singular, with corank bounded below by a count of monomials and equal to it for a generic tensor with a single zero entry.
\end{abstract}

\maketitle

\section{Introduction}

Let $T$ be a positive tensor of format $n_1\times\dots\times n_r$, and for each mode $k$ let $\mu^{(k)}\in\R^{n_k}_{>0}$ be target margins with a common total $\tau$. Repeatedly rescaling the slices of $T$ so that its mode-$k$ margins equal $\mu^{(k)}$ converges to a tensor
\[
P=T\circ\bigl(u^{(1)}\otimes\dots\otimes u^{(r)}\bigr),\qquad
\textstyle\sum_{c:\,c_k=i}P_c=\mu^{(k)}_i\quad(1\le k\le r,\ 1\le i\le n_k),
\]
which is the unique tensor of this form with these margins~\cite{Kruithof,Sinkhorn,FranklinLorenz}. For $r=2$ this is matrix scaling, known as the Sinkhorn--Knopp algorithm, as Kruithof's double-factor method, and, in statistics, as iterative proportional fitting; it also arises in entropically regularized optimal transport, where the marginals are arbitrary. Everything below allows arbitrary positive margins; the special targets $\mu^{(1)}=\ones$ and $\mu^{(2)}=\frac mn\ones$ give what Rowland and Wu call the Sinkhorn limit.

The entries of $P$ are algebraic over the entries of $T$ and the margins. For $2\times2$ matrices they involve square roots~\cite{Nathanson,Fang25}. Rowland and Wu~\cite{RW} conjectured, on the basis of extensive computation, that the top-left entry of the limit of an $m\times n$ matrix is a root of an explicit polynomial of degree $\binom{m+n-2}{m-1}$; Fang~\cite{Fang25} proved the degree bound by viewing the scaling factors as a point on a Segre variety, and later proved the full conjecture~\cite{Fang26}.

We extend this to tensors of any order with arbitrary margins. Write $y=u^{(1)}\otimes\dots\otimes u^{(r)}$. The margin conditions are \emph{linear} in $y$, and $y$ lies in the cone over the Segre variety $\Sigma=\PP^{n_1-1}\times\dots\times\PP^{n_r-1}$, of dimension $d=\sum_k(n_k-1)$. After normalization the conditions are $d$ multilinear forms $\ell_1,\dots,\ell_d$; adding the form $\ell_x$ that sets the corner entry to $x$ gives $d+1$ forms on a $d$-dimensional variety. For generic $T$ they have a common zero exactly when $x$ is the corner entry of a solution. The number of complex solutions, $\deg\Sigma$, is known: it is the maximum likelihood degree of the scaled Segre variety~\cite{ABBGHHNRS}. Our main result (Theorem~\ref{thm:main}) is that the multilinear resultant $\Res_\Sigma(\ell_1,\dots,\ell_d,\ell_x)$ is, up to a factor independent of $x$, the product of $x-x_\xi$ over all complex solutions $\xi$. By a theorem of Sturmfels and Zelevinsky~\cite{SZ}, it equals a single Sylvester determinant $\det\Phi(x)$ of size $(d+1)N$ with $x$ appearing in exactly $N=\binom{d}{n_1-1,\dots,n_r-1}=\deg\Sigma$ columns, so that the corner entry is a generalized eigenvalue of an explicit $N\times N$ pencil (Corollary~\ref{cor:pencil}).

Section~\ref{sec:structure} identifies the leading coefficient with the principal $A$-determinant (a product of hyperdeterminants of faces), shows that the constant term is also such a product, and determines the content. Section~\ref{sec:matrix} treats matrices, where the pencil has a diagonal form; this form was conjectured by Rowland and Wu~\cite{RW} and proved by Fang~\cite{Fang26}, and we give a short proof in Pl\"ucker coordinates. Theorem~\ref{thm:select} characterizes the limit among the roots for every positive $T$: it is the only root for which $\Phi$ has a left null vector of monomials at a positive point. Section~\ref{sec:other} accounts for the other roots, which come from the same scaling equations with complex factors (equivalently, from the other critical points of the dual potential); the real ones are positive scalings of sign-twisted copies of $T$. Section~\ref{sec:zeros} treats tensors with zero entries: for a support $S$, the number of solutions is $\operatorname{vol}(Q_S)/\iota(S)$, the normalized volume of the polytope of $S$ divided by a lattice index; the eliminant is the resultant on the toric variety of $S$; and the Sylvester matrix becomes an identically singular pencil, whose corank we bound from both sides and determine for a generic tensor with a single zero entry. Appendix~\ref{app:examples} gives numerical examples, including cases in which several roots lie in the range of possible values of the corner entry, a degenerate tensor of reduced degree, and a matrix with zero entries.

Code accompanying this paper is available at \url{https://github.com/shankarsivarajan/sinkhorn-eliminant}.

\section{The Segre formulation}\label{sec:segre}

Fix the format $\mathbf n=(n_1,\dots,n_r)$ with all $n_j\geq2$, write $k_j=n_j-1$ and $d=k_1+\dots+k_r$, and set
\[
N=\binom{d}{k_1,\dots,k_r}=\deg\Sigma.
\]
Index cells by $c=(c_1,\dots,c_r)$, write $\one=(1,\dots,1)$ for the corner, $t_c$ for the entries of $T$, and $y_c=u^{(1)}_{c_1}\cdots u^{(r)}_{c_r}$ for the Segre coordinates. Let $\sigma(y)=\sum_ct_cy_c$ and define the multilinear forms
\[
\ell_{k,i}(y)=\sum_c\Bigl(\delta_{c_k,i}-\frac{\mu^{(k)}_i}{\tau}\Bigr)t_c\,y_c\quad(1\le k\le r,\ 2\le i\le n_k),
\qquad
\ell_x(y)=t_\one y_\one-\frac{x}{\tau}\,\sigma(y).
\]
There are $d$ forms $\ell_{k,i}$; we list them as $\ell_1,\dots,\ell_d$.

\begin{lemma}\label{lem:segre}
A point $y\in\Sigma$ with $\sigma(y)\neq0$ is a common zero of $\ell_1,\dots,\ell_d$ if and only if $P=\frac{\tau}{\sigma(y)}\,T\circ y$ has margins $\mu^{(1)},\dots,\mu^{(r)}$. In that case $\ell_x(y)=0$ exactly when $x=P_\one$.
\end{lemma}

\begin{proof}
The mode-$k$ margin of $P$ at $i$ is $\frac\tau{\sigma(y)}\sum_{c_k=i}t_cy_c$, so $\ell_{k,i}(y)$ equals $\frac{\sigma(y)}{\tau}$ times the difference between this margin and $\mu^{(k)}_i$. The forms with $i=1$ are omitted because the margins in each mode sum to $\tau$ automatically. Finally, $\ell_x(y)=\frac{\sigma(y)}{\tau}(P_\one-x)$.
\end{proof}

Thus the complex solutions of the scaling problem correspond to the points of $Z=\Sigma\cap\{\ell_1=\dots=\ell_d=0\}$ with $\sigma\neq0$, and the scaling limit corresponds to the unique positive one.

\begin{lemma}\label{lem:generic}
Fix margins with $\tau\neq0$ and all $\mu^{(k)}_i\neq0$ (for instance, positive). For $T$ outside a proper Zariski-closed subset, $Z$ lies in the dense torus $\Sigma^\circ$ of $\Sigma$ and consists of $N$ simple points, at each of which $\sigma\neq0$.
\end{lemma}

\begin{proof}
Each $y\in\Sigma$ lies in the torus orbit $O_F$ of a unique face $F=F_1\times\dots\times F_r$ ($\emptyset\neq F_j\subseteq[n_j]$), and $y_c\neq0$ exactly for $c\in F$. For fixed $y\in O_F$, after rescaling the variables $t_c$ ($c\in F$) by the nonzero numbers $y_c$, the $\ell_{k,i}(y)$ become linear forms in $(t_c)_{c\in F}$ with coefficient vectors $\bigl(\chi_{k,i}-\frac{\mu^{(k)}_i}{\tau}\one\bigr)|_F$, where $\chi_{k,i}$ is the indicator of the slice $c_k=i$. The vectors $\chi_{k,i}|_F$ ($i\in F_k$, all $k$) span a space of dimension $\dim F+1$ containing $\one_F$. If $F\neq[n_1]\times\dots\times[n_r]$, choose $k$ with $F_k\neq[n_k]$: either some $i\geq2$ is not in $F_k$, and then the $(k,i)$ vector is $-\frac{\mu^{(k)}_i}\tau\one_F\neq0$, or $F_k=\{2,\dots,n_k\}$, and then the $(k,i)$ vectors for $i\geq2$ sum to $\frac{\mu^{(k)}_1}\tau\one_F\neq0$. In both cases $\one_F$, and hence every $\chi_{k,i}|_F$, lies in the span of our vectors, so the forms impose $\dim F+1$ conditions on $T$. The incidence variety $\{(T,y):y\in O_F,\ \ell_1(y)=\dots=\ell_d(y)=0\}$ therefore has dimension less than the number of cells, and for generic $T$ we get $Z\cap O_F=\emptyset$. For $F$ the whole box the same computation gives $d$ independent conditions, so $I=\{(T,y):y\in\Sigma^\circ,\ \ell_1=\dots=\ell_d=0\}$ is a vector bundle over $\Sigma^\circ$, smooth and irreducible, of dimension equal to the number of cells. Its projection to $T$ is dominant, since for the rank-one tensor $T_c=\tau^{1-r}\prod_k\mu^{(k)}_{c_k}$, the point $y=\one$ lies in $Z$ and is a simple zero (for positive $\mu$, every positive $T$ has a positive solution), so it is generically finite and, by generic smoothness, has reduced generic fibers. With no zeros on the boundary of $\Sigma$, Bernstein's theorem~\cite{Bernstein} counts the torus zeros, with multiplicity, as the normalized volume of $\Delta_{n_1-1}\times\dots\times\Delta_{n_r-1}$, which is $\deg\Sigma=N$. Finally, a point of $Z\cap\Sigma^\circ$ with $\sigma=0$ annihilates $f=\sum_ct_c\prod_ju^{(j)}_{c_j}$ and all of its logarithmic derivatives $u^{(k)}_i\partial f/\partial u^{(k)}_i$, so it is a singular point of $\{f=0\}$ in the torus; that happens only for $T$ in a proper closed subset (whose closure is the dual variety).
\end{proof}

\section{The main theorem}\label{sec:main}

For a multidegree $a=(a_1,\dots,a_r)$ let $S(a)$ be the space of polynomials of multidegree $a$ in the variables $u^{(1)},\dots,u^{(r)}$, so $\dim S(a)=\prod_j\binom{a_j+k_j}{k_j}$. Put $K_0=0$, $K_j=k_1+\dots+k_j$ ($j\ge1$), and
\[
m=(m_1,\dots,m_r),\qquad m_j=1+K_{j-1}.
\]
Each $\ell_s$ has multidegree $\one$. The \emph{Sylvester map} is
\[
\Phi(x):\ S(m-\one)^{\oplus(d+1)}\longrightarrow S(m),\qquad (g_1,\dots,g_d,g_x)\longmapsto
\sum_{s=1}^dg_s\ell_s+g_x\ell_x.
\]
Explicitly, in monomial bases (rows indexed by monomials $u^a$ of multidegree $m$, columns by pairs $(s,u^b)$ with $1\le s\le d+1$ and $u^b$ of multidegree $m-\one$, where $\ell_{d+1}=\ell_x$), the entry in row $u^a$ and column $(s,u^b)$ is the coefficient of $y_c$ in $\ell_s$ if $u^a=u^b\,y_c$ for a cell $c$, and $0$ otherwise. Thus every entry is $0$, $(\delta_{c_k,i}-\mu^{(k)}_i/\tau)\,t_c$, or $\delta_{c,\one}t_\one-(x/\tau)\,t_c$.

\begin{lemma}\label{lem:square}
$\Phi(x)$ is square, of size $(d+1)N$, and $x$ enters only the $N=\dim S(m-\one)$ columns of the last summand, linearly.
\end{lemma}

\begin{proof}
$\dim S(m-\one)=\prod_j\binom{K_j}{k_j}=N$. Since $\binom{1+K_j}{k_j}=\binom{K_j}{k_j}\frac{1+K_j}{1+K_{j-1}}$, the product telescopes: $\dim S(m)=N\prod_j\frac{1+K_j}{1+K_{j-1}}=(d+1)N$.
\end{proof}

\begin{theorem}\label{thm:main}
For every $T$ and $\mu$, $\det\Phi(x)=\pm\Res_\Sigma(\ell_1,\dots,\ell_d,\ell_x)$, and when $T$ and $\mu$ are positive, this vanishes at $x=P_\one$. Suppose moreover that $Z$ is contained in the dense torus of $\Sigma$ (by Lemma~\ref{lem:generic} this holds for generic $T$). Then
\[
\det\Phi(x)=\pm\Res_\Sigma(\ell_1,\dots,\ell_d,\ell_x)
=C\prod_{\xi\in Z}\ell_x(\xi)^{\operatorname{mult}_\xi}
=C'\prod_{\xi\in Z,\ \sigma(\xi)\neq0}\bigl(x-x_\xi\bigr)^{\operatorname{mult}_\xi},
\]
where $\operatorname{mult}_\xi$ is the intersection multiplicity, $\sum_\xi\operatorname{mult}_\xi=N$, $x_\xi=\tau\,t_\one\xi_\one/\sigma(\xi)$ is the corner entry of the solution $\xi$, and $C\neq0$ and $C'$ do not depend on $x$. For generic $T$ the polynomial $\det\Phi(x)$ has degree exactly $N$, with the corner entries of the $N$ complex solutions as its roots.
\end{theorem}

\begin{proof}
$\Res_\Sigma$ is the resultant of type $(k_1,\dots,k_r;1,\dots,1)$: an irreducible polynomial in the coefficients of $d+1$ multilinear forms that vanishes exactly when they have a common zero on $\Sigma$~\cite[Ch.~13, \S2A]{GKZ}. Since $\min(k_j,1)=1$ for all $j$, by Sturmfels and Zelevinsky~\cite{SZ} (see~\cite[Ch.~13, Prop.~2.2 and (2.3)]{GKZ}), the resultant equals, up to sign, the determinant of the Sylvester map $S(m^\pi-\one)\otimes\C^{d+1}\to S(m^\pi)$ for each of the $r!$ vectors $m^\pi_j=1+\sum_{\pi(i)<\pi(j)}k_i$, one for each permutation $\pi$ of the factors. For the identity permutation this is our $m$, and $\det\Phi=\pm\Res_\Sigma$ identically in the coefficients of the forms; being a polynomial identity, it holds for our specialized coefficients. At $x=P_\one$ the forms have the common zero $y^*$ given by the limit, so the resultant vanishes.

When $Z$ lies in the torus (it is then finite, being closed in $\Sigma$), the Poisson formula for sparse resultants~\cite[Thm.~1.1]{DS} gives $\Res_\Sigma(\ell_1,\dots,\ell_d,f)=C\prod_{\xi\in Z}f(\xi)^{\operatorname{mult}_\xi}$ for every $f$ of multidegree $\one$. Here $C$ is a product of powers of directional resultants of $\ell_1,\dots,\ell_d$; these are nonzero because $Z$ meets no boundary orbit, and $C$ does not depend on $f$. By Bernstein's theorem~\cite{Bernstein} the total multiplicity is the normalized volume of $\Delta_{n_1-1}\times\dots\times\Delta_{n_r-1}$, that is, $\deg\Sigma=N$. For $f=\ell_x$ each factor is $\ell_x(\xi)=t_\one\xi_\one-\frac x\tau\sigma(\xi)$, which is $-\frac{\sigma(\xi)}\tau(x-x_\xi)$ if $\sigma(\xi)\neq0$ and independent of $x$ otherwise. By Lemma~\ref{lem:segre} the $x_\xi$ are the corner entries of the complex solutions. The last sentence follows from Lemma~\ref{lem:generic}.
\end{proof}

\begin{corollary}[Eigenvalue form]\label{cor:pencil}
Write $\Phi(x)=[\,M_0\mid K-xJ\,]$, where $M_0$ collects the first $dN$ columns and $K-xJ$ the last $N$. Whenever $\det\Phi\not\equiv0$ (in particular for generic $T$), $M_0$ has full column rank; let the columns of $Z_0$, with entries in $\Q(T,\mu)$, span its left kernel. Then
\[
\det\Phi(x)=c\,\det\bigl(Z_0^{\!\top}K-x\,Z_0^{\!\top}J\bigr),
\]
so $P_\one$ is a generalized eigenvalue of an explicit $N\times N$ pencil. More generally, let $\xi\in Z$ with $\sigma(\xi)\neq0$, and suppose $x_\xi$ is a simple root of $\det\Phi$. Then the left null vector of $\Phi(x_\xi)$ is, up to scale, the evaluation functional $h\mapsto h(\xi)$ on $S(m)$. Hence it determines every ratio $u^{(k)}_i/u^{(k)}_{i'}$ of $\xi$, and thus the whole solution $P_\xi=\frac{\tau}{\sigma(\xi)}T\circ\xi$, with entries in $\Q(T,\mu)(x_\xi)$. For $\xi=y^*$ (the Segre point of the limit), this recovers the limit from $P_\one$.
\end{corollary}

\begin{proof}
Multiply $\Phi$ on the left by an invertible matrix whose last $N$ rows are $Z_0^{\!\top}$; the result is block triangular. The functional $h\mapsto h(\xi)$ is nonzero, and it kills every $\sum g_s\ell_s+g_x\ell_{x_\xi}$ because $\ell_1,\dots,\ell_d$ and $\ell_{x_\xi}$ all vanish at $\xi$. When the root is simple the left kernel is one-dimensional. Since $m_k\geq1$ for every $k$, the monomials of $S(m)$ include pairs differing by one variable of each mode, and the corresponding ratios of coordinates of the null vector are the ratios $u^{(k)}_i/u^{(k)}_{i'}$.
\end{proof}

\begin{theorem}[The root of the limit]\label{thm:select}
Let $T$ and the margins be positive, let $P^*$ be the limit, and let $y^*\in\Sigma$ be its Segre point. For $y\in\Sigma$ write $\operatorname{ev}_y=(y^a)_a$ for the vector of monomials of multidegree $m$ evaluated at $y$, a row vector indexed like the rows of $\Phi$.
\begin{enumerate}
\item $P^*$ is the only solution with all entries positive, and $y^*$ is a simple point of $Z$.
\item For $x\in\C$, the left kernel of $\Phi(x)$ contains $\operatorname{ev}_y$ for some $y\in\Sigma$ with all coordinates positive if and only if $x=P^*_\one$, and then $y=y^*$. In particular $\det\Phi(P^*_\one)=0$.
\item If $P^*_\one$ is a simple root of $\det\Phi$, its left null vector is, up to scale, $\operatorname{ev}_{y^*}$, which has all entries positive. If moreover $Z$ lies in the torus and all roots are simple, then $P^*_\one$ is the only root of $\det\Phi$ whose left null vector can be scaled to have all entries positive.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Existence and uniqueness of the positive scaling are classical~\cite{Sinkhorn,FranklinLorenz}. To show that $y^*$ is a simple zero, scale $y^*$ so that $T\circ y^*=P^*$, and use the coordinates $a=\log u$, writing tangent vectors as $\alpha=(\alpha^{(1)},\dots,\alpha^{(r)})$. The directions with $\alpha^{(k)}=\lambda_k\one$ for every $k$ are tangent to the fibers over $\Sigma$, so $T_{y^*}\Sigma$ is the quotient by them. The derivative of the map $a\mapsto(\text{all margins of }T\circ e^a)$ at $y^*$ is the symmetric matrix $A$ of the form $q(\alpha)=\sum_cP^*_c\bigl(\sum_k\alpha^{(k)}_{c_k}\bigr)^2$. Since $P^*>0$, $A$ is positive semidefinite, and $A\alpha=0$ exactly when $\sum_k\alpha^{(k)}_{c_k}=0$ for all $c$, that is, when $\alpha^{(k)}=\lambda_k\one$ with $\sum_k\lambda_k=0$.

Now let $\alpha$ satisfy $d\ell_{k,i}(\alpha)=0$ for $i\geq2$. Summing over $i$ gives $\sum_i\ell_{k,i}=0$ identically when $\ell_{k,1}$ is defined by the same formula, so also $d\ell_{k,1}(\alpha)=0$. As $\ell_{k,i}=M_{k,i}-\frac{\mu^{(k)}_i}{\tau}\sigma$ with $M_{k,i}=\sum_{c_k=i}t_cy_c$, this reads $(A\alpha)^{(k)}_i=\frac{\mu^{(k)}_i}{\tau}\,d\sigma(\alpha)$ for all $k,i$. Let $e$ be the vector with $e^{(1)}=\one$ and $e^{(k)}=0$ for $k\geq2$, so that $Ae=(\mu^{(1)},\dots,\mu^{(r)})$. Then $A\bigl(\alpha-\frac{d\sigma(\alpha)}{\tau}e\bigr)=0$, so every $\alpha^{(k)}$ is a multiple of $\one$, and $\alpha$ is zero in $T_{y^*}\Sigma$. Thus $\ell_1,\dots,\ell_d$ have independent differentials at $y^*$, and $y^*$ is a simple zero.

(2) The entry of $\operatorname{ev}_y\Phi(x)$ in the column $(s,u^b)$ is $y^b\ell_s(y)$, with $\ell_{d+1}=\ell_x$. If $y$ is positive then $y^b>0$, so $\operatorname{ev}_y$ lies in the left kernel exactly when $\ell_1(y)=\dots=\ell_d(y)=\ell_x(y)=0$. Since $\sigma(y)>0$, Lemma~\ref{lem:segre} shows that this means $\frac\tau{\sigma(y)}T\circ y$ is a positive solution with corner entry $x$, hence equals $P^*$ by (1).

(3) A simple root has a one-dimensional left kernel, which by (2) is spanned by $\operatorname{ev}_{y^*}$. For another simple root $x_\xi$, the left null vector is $\operatorname{ev}_\xi$ by Corollary~\ref{cor:pencil}. If it can be scaled to be positive, then all ratios of monomials at $\xi$ are positive. These include all ratios $u^{(k)}_i/u^{(k)}_{i'}$, so $\xi$ is positive and $\xi=y^*$.
\end{proof}

Thus the limit is distinguished from the other roots by positivity of the whole solution, read off from the null vector of $\Phi$. When $Z$ lies in the torus, Theorem~\ref{thm:select}(1) shows that the factor $x-P^*_\one$ occurs in $\det\Phi$ with multiplicity one unless another complex solution has the same corner entry.

Since Theorem~\ref{thm:main} applies to any entry after permuting the indices, every entry of the limit is a root of a determinant of this kind; when $P^*_\one$ is a simple root of $\det\Phi$, a single corner determinant and its left null vector already recover all entries of $P^*$ via Corollary~\ref{cor:pencil}.

\begin{remark}
Theorem~\ref{thm:main} needs no genericity beyond the assumption on $Z$; there are $r!$ admissible multidegrees, one for each ordering of the factors, and all give the same determinant up to sign.
\end{remark}

\section{Leading and constant coefficients}\label{sec:structure}

Write $R(x)=\det\Phi(x)$. We treat the entries $t_c$ as indeterminates and the margins as coordinates on the linear space of margin vectors with a common total $\tau$, so the coefficients of $R$ lie in $\mathcal R=\Q[T,\mu][\tau^{-1}]$; ``up to a unit'' means up to a factor $q\tau^e$ with $q\in\Q^\times$ and $e\in\Z$. Let $A=\{e_{c}\}\subset\Z^{n_1}\oplus\dots\oplus\Z^{n_r}$ be the vertex set of $\Delta_{n_1-1}\times\dots\times\Delta_{n_r-1}$. For a face $F=F_1\times\dots\times F_r$ ($\emptyset\neq F_j\subseteq[n_j]$) let $T_F$ be the corresponding subtensor and $\Disc_F(T)$ its $A$-discriminant $\Delta_{A\cap F}$: $t_c$ for a cell, the $k\times k$ minor for a square face of a matrix, Cayley's hyperdeterminant for a $2\times2\times2$ face, and in general the hyperdeterminant of $T_F$ when it is nontrivial (and $1$ otherwise)~\cite{GKZ}. The principal $A$-determinant is $E_A(T)=\prod_F\Disc_F(T)$, with all multiplicities equal to one because the toric variety $X_A=\Sigma$ is smooth~\cite[Ch.~10, Thm.~1.2]{GKZ}.

\begin{theorem}\label{thm:lead}
Up to a unit, the leading coefficient of $R(x)$ is $E_A(T)$; in particular it does not depend on the margins except through a power of $\tau$.
\end{theorem}

\begin{proof}
The coefficient of $x^N$ is $(-1/\tau)^N\Res_\Sigma(\ell_1,\dots,\ell_d,\sigma)$. A resultant is unchanged by adding to one form a multiple of another of the same multidegree, so we may replace $\ell_{k,i}$ by $M_{k,i}(y)=\sum_{c_k=i}t_cy_c$, which removes $\mu$. Write $f(u)=\sum_ct_c\prod_ju^{(j)}_{c_j}$, the polynomial with support $A$ and coefficients $T$. Then $\sigma=f$ and $M_{k,i}=u^{(k)}_i\,\partial f/\partial u^{(k)}_i$, and together these span the space of all logarithmic derivatives of $f$ and $f$ itself (the omitted $i=1$ derivatives are determined by the Euler relations $\sum_iu^{(k)}_i\partial f/\partial u^{(k)}_i=f$). The $A$-resultant is the resultant on the toric variety $X_A=\Sigma$, so $\Res_\Sigma(M,\sigma)$ is, up to a nonzero constant, the principal $A$-determinant $E_A(f)=R_A\bigl(u\,\partial f/\partial u,f\bigr)$ as defined in~\cite[Ch.~10, (1.1)]{GKZ}. By~\cite[Ch.~10, Thm.~1.2]{GKZ}, since $X_A=\Sigma$ is smooth, it is the product of the discriminants of all faces, each to the first power.
\end{proof}

\begin{corollary}
The degree of $R$ is less than $N$ exactly on the hypersurface $E_A(T)=0$, that is, when some face of $T$ has vanishing hyperdeterminant (or minor, or entry).
\end{corollary}

The faces through the corner and the others play different roles.

\begin{proposition}\label{prop:content}
If $F$ does not contain the corner, then $\Disc_F(T)$ divides every coefficient of $R(x)$.
\end{proposition}

\begin{proof}
For generic $T$ with $\Disc_F(T)=0$, the restriction of $f$ to the face $F$ has a singular point in its torus, since by definition $\{\Disc_F=0\}$ is the closure of the set of such coefficient vectors~\cite[Ch.~9, (1.1) and Def.~1.2]{GKZ}. This gives a point $\xi\in\Sigma$ in the torus orbit of $F$ at which $f$ and all its logarithmic derivatives vanish, that is, all margins of $T\circ\xi$ are zero. So $\sigma(\xi)=0$ and every $\ell_{k,i}(\xi)=0$. Since $\one\notin F$, also $\xi_\one=0$, hence $\ell_x(\xi)=0$ for every $x$, and $R\equiv0$. As this holds on a dense subset of the hypersurface $\Disc_F=0$, the irreducible polynomial $\Disc_F$ divides $R$ as a polynomial in $T$ and $x$, and being free of $x$, it divides each coefficient.
\end{proof}

\begin{proposition}\label{prop:const}
For $1\le k\le r$ let $T^{(k)}$ be the slab $\{t_c:c_k\geq2\}$, of format $n_1\times\dots\times(n_k-1)\times\dots\times n_r$, let $A_k$ be its vertex configuration, and let $N_k=\binom{d-1}{k_1,\dots,k_k-1,\dots,k_r}$ be the degree of $\Sigma_k=\Sigma\cap\{u^{(k)}_1=0\}$. Up to a unit,
\[
R(0)=t_\one^N\prod_{k=1}^r\bigl(\mu^{(k)}_1\bigr)^{N_k}E_{A_k}\bigl(T^{(k)}\bigr).
\]
\end{proposition}

\begin{proof}
At $x=0$, $\ell_x=t_\one\,u^{(1)}_1\cdots u^{(r)}_1$. The resultant is multiplicative in its last argument, and $\Res_\Sigma(\ell_1,\dots,\ell_d,u^{(k)}_1)=\pm\Res_{\Sigma_k}(\ell_1|_{\Sigma_k},\dots,\ell_d|_{\Sigma_k})$, so $R(0)=\pm t_\one^N\prod_kR_k$ with $R_k$ the latter resultant. On $\Sigma_k$ only cells of $T^{(k)}$ survive. Write $\sigma_k$ and $M^{(k)}_{j,i}=\sum_{c\in T^{(k)},\,c_j=i}t_cy_c$ for the restricted total and margin forms. For mode $k$ the restricted forms $\ell_{k,i}|_{\Sigma_k}=M^{(k)}_{k,i}-\frac{\mu^{(k)}_i}\tau\sigma_k$ ($2\le i\le n_k$) sum to $\frac{\mu^{(k)}_1}{\tau}\sigma_k$, and the matrix taking $(M^{(k)}_{k,i})_{i\geq2}$ to them has determinant $\mu^{(k)}_1/\tau$. So, after a triangular change of basis of determinant $\mu^{(k)}_1/\tau$, the $d$ restricted forms become $\sigma_k$, $M^{(k)}_{k,i}$ ($i\geq3$) and $M^{(k)}_{j,i}$ ($j\neq k$, $i\geq2$); the other modes are handled by subtracting multiples of $\sigma_k$. Since $\Res_{\Sigma_k}$ has degree $N_k$ in each argument, $R_k=\pm(\mu^{(k)}_1/\tau)^{N_k}\Res_{\Sigma_k}(M^{(k)},\sigma_k)$, and the last resultant is, up to a nonzero constant, $E_{A_k}(T^{(k)})$, exactly as in the proof of Theorem~\ref{thm:lead}.
\end{proof}

Thus both extreme coefficients of $R$ are products of face discriminants. In particular, $R(0)\neq0$ for generic $T$ and any margins with all $\mu^{(k)}_1\neq0$.

\begin{theorem}\label{thm:content}
Fix margins with $\tau\neq0$ and all $\mu^{(k)}_i\neq0$. As a polynomial in $x$, $R(x)$ has content, up to a unit,
\[
c(T)=t_\one\prod_{F\not\ni\one}\Disc_F(T),
\]
the product over all faces not containing the corner (including the vertices $c\neq\one$, which contribute $t_c$). Consequently $R=c(T)\,\tilde E_T(x)$, where $\tilde E_T$ is primitive of degree $N$; up to a unit, its leading coefficient and constant term are
\[
\prod_{F\ni\one,\ F\neq\{\one\}}\Disc_F(T)
\qquad\text{and}\qquad
t_\one^{N-1}\prod_k\bigl(\mu^{(k)}_1\bigr)^{N_k}\prod_{F\not\ni\one}\Disc_F(T)^{\,e_F-1},
\]
where $e_F=\#\{k:1\notin F_k\}$. Moreover $\tilde E_T$ is a power of an irreducible polynomial in $\C[T,x]$.
\end{theorem}

\begin{proof}
The content divides the leading coefficient $E_A(T)$ (Theorem~\ref{thm:lead}), which is squarefree and free of $\mu$, and is a product of irreducible face discriminants that are pairwise non-associate, since each $\Disc_F$ involves exactly the variables $t_c$, $c\in F$ (see below). So $c=\prod_{F\in S}\Disc_F$ for some set $S$ of faces. Proposition~\ref{prop:content} gives $F\in S$ for every $F\not\ni\one$. At $t_\one=0$ we have $\ell_x=-\frac x\tau\sigma$, so $R=(-x/\tau)^NE_A(T)|_{t_\one=0}=0$, since $t_\one$ is a factor of $E_A$; hence $\{\one\}\in S$. Now let $F\ni\one$ be a face of positive dimension with nontrivial discriminant. The discriminant $\Disc_F$ is irreducible~\cite[Ch.~9, Def.~1.2]{GKZ} and invariant up to sign under permutations of the indices within each mode of $F$. These permutations act transitively on the cells of $F$, so the nonconstant polynomial $\Disc_F$ involves every $t_c$ with $c\in F$, in particular $t_\one$. By Proposition~\ref{prop:const}, $R(0)$ is a nonzero polynomial whose only dependence on $t_\one$ is the factor $t_\one^N$, since the slabs do not contain the corner. An irreducible polynomial involving $t_\one$ and not associate to $t_\one$ cannot divide it. Hence $F\notin S$.

The formula for $\tilde E_T(0)=R(0)/c(T)$ follows from Proposition~\ref{prop:const}. Every face $F\not\ni\one$ lies in exactly the $e_F\geq1$ slabs $T^{(k)}$ with $1\notin F_k$, and $E_{A_k}(T^{(k)})$ is the product of the discriminants of the faces of $T^{(k)}$.

For the last claim, let $I$ be the incidence variety of Lemma~\ref{lem:generic}. It is irreducible, and its projection to $T$ has degree $N$ with reduced generic fibers. By Theorem~\ref{thm:main}, $\tilde E_T(x)$ is, up to its leading coefficient, the field norm of $x-\tau t_\one y_\one/\sigma(y)$ from the function field of $I$ to $\C(T)$, which is a power of the minimal polynomial of $\tau t_\one y_\one/\sigma(y)$.
\end{proof}

\begin{remark}[Degenerate tensors]
For special positive $T$ the full determinant $R$ can vanish identically. For instance, by Proposition~\ref{prop:content} this happens for a $3\times3$ matrix with a vanishing $2\times2$ minor away from the $(1,1)$ entry. The right object is therefore $\tilde E_T$. Since the limit depends continuously on $T$, the identity $\tilde E_T(P_\one)=0$, valid for generic $T$, holds for \emph{every} positive $T$. The coefficients of $\tilde E_T$ have no common factor, so $\tilde E_T\not\equiv0$ outside a subset of codimension at least two.
\end{remark}

\section{Matrices}\label{sec:matrix}

For $r=2$, Corollary~\ref{cor:pencil} gives an $N\times N$ pencil with $N=\binom{m+n-2}{m-1}$ whose determinant is the eliminant of the top-left entry. The faces with nontrivial discriminant are then exactly the square submatrices, so the coefficients in Section~\ref{sec:structure} are products of minors: the leading coefficient of $\tilde E_T$ is the product of the minors of size at least two that contain $t_{11}$, and the minors avoiding both the first row and the first column enter its constant term. Rowland and Wu~\cite{RW} found, and Fang~\cite{Fang26} proved, a diagonal form of this eliminant, in which the matrix enters only through minors on a diagonal and the margins only through an integer-coefficient matrix. Two regular pencils with the same simple eigenvalues are equivalent, so for generic $T$ the two forms differ by a change of bases; we give a short proof of this formula.

\medskip
\noindent\emph{Pl\"ucker coordinates and derivations.}
Let $e_1,\dots,e_M$ be the standard basis of $\C^M$, totally ordered. For a $k$-subset $J=\{j_1<\dots<j_k\}$ write $e_J=e_{j_1}\wedge\dots\wedge e_{j_k}$. The Pl\"ucker vector of the row space $V$ of a full-rank $k\times M$ matrix $W$ is $\omega=\sum_J\omega_Je_J$, with $\omega_J$ the maximal minor of $W$ on the columns $J$. A matrix $L$ acts on $\wedge^k\C^M$ as the derivation $D_L(v_1\wedge\dots\wedge v_k)=\sum_iv_1\wedge\dots\wedge Lv_i\wedge\dots\wedge v_k$.

\begin{lemma}\label{lem:matrix}
In the basis $(e_J)$, $(D_L)_{J,J}=\sum_{a\in J}L_{aa}$; if $J'=J\setminus\{b\}\cup\{a\}$ with $b\in J$, $a\notin J$, then $(D_L)_{J,J'}=\operatorname{sgn}(J,J')L_{ba}$ with $\operatorname{sgn}(J,J')=(-1)^{\#\{z\in J\cap J':\min(a,b)<z<\max(a,b)\}}$; all other entries vanish.
\end{lemma}

\begin{proof}
The term of $D_Le_{J'}$ contributing to $e_J$ replaces $e_a$ by $e_b$; sorting moves $e_b$ past exactly the elements of $J\cap J'$ strictly between $a$ and $b$.
\end{proof}

\begin{lemma}\label{lem:eig}
If $g\in V$ then $D_{gq^\top}\omega=(q\cdot g)\,\omega$; if $q\perp V$ then $D_{gq^\top}\omega=0$.
\end{lemma}

\begin{proof}
With $\omega=v_1\wedge\dots\wedge v_k$, $D_{gq^\top}\omega=\sum_i(q\cdot v_i)\,v_1\wedge\dots\wedge g\wedge\dots\wedge v_k$. If $q\perp V$ every term vanishes; if $g\in V$ take $v_1=g$.
\end{proof}

Let $T\in\R^{m\times n}_{>0}$ with row targets $\rho=\mu^{(1)}$ and column targets $\kappa=\mu^{(2)}$. Index $\C^{m+n}$ by $1<\dots<m<1'<\dots<n'$, let $\omega_J(B)$ be the maximal minor of $[I_m\mid B]$ on the columns $J$, and put
\[
\alpha=(\ones_m,\kappa),\qquad\beta=(-\rho,\ones_n),\qquad
L=\alpha\beta^\top+\rho_1\alpha e_1^{\!\top}-\kappa_1e_{1'}\beta^\top.
\]
The \emph{link} $\link$ is the set of $m$-subsets $J$ with $1'\in J$, $1\notin J$; it corresponds to pairs $I=\{2,\dots,m\}\setminus J$ and $K=\{k\in\{2,\dots,n\}:k'\in J\}$ with $|I|=|K|$, so $|\link|=N$. For $J\in\link$ let $J^*=J\setminus\{1'\}\cup\{1\}$, $Q=(D_L-\rho_1)|_{\link\times\link}$, and $s_J=(D_L)_{J,J^*}$. By Lemma~\ref{lem:matrix}, $Q_{J,J}=\sum_{k\in K}\kappa_k-\sum_{i\in[m]\cap J}\rho_i-\rho_1$, $Q_{J,J'}=\operatorname{sgn}(J,J')\alpha_b\beta_a$ for $J'=J\setminus\{b\}\cup\{a\}$ avoiding $1,1'$, and $s_J=(-1)^{m-1-|I|}\rho_1\kappa_1$.

\begin{theorem}[Fang~\cite{Fang26}]\label{thm:fang}
With $\hat\Delta_J=\omega_J(T)$ and $\hat\Gamma_J=s_Jt_{11}\,\omega_{J^*}(T)$, the top-left entry $x=p_{11}$ of the limit is a root of
\[
F(x)=\det\bigl(\diag(\hat\Gamma)+x\,\diag(\hat\Delta)\,Q\bigr).
\]
\end{theorem}

\begin{proof}
Let $V$ be the row space of $[I\mid P]$ with Pl\"ucker vector $\omega$. The margins say $\alpha\in V$ and $\beta\perp V$, so Lemma~\ref{lem:eig} gives $D_L\omega=(\beta\cdot\alpha+\rho_1)\omega=\rho_1\omega$. For $J\in\link$ the coordinates $J'\notin\link$ that can occur in $(D_L\omega)_J$ come from $b=1'$ or $a=1$, where $L_{1',a}=0$ ($a\neq1$) and $L_{b,1}=0$ ($b\neq1'$); hence $\sum_{J'\in\link}Q_{J,J'}\omega_{J'}(P)+s_J\omega_{J^*}(P)=0$. Since $[I\mid P]=\diag(\lambda)[I\mid T]\diag(\lambda^{-1},\nu)$ for the scaling vectors $\lambda,\nu$, each $\omega_J(P)$ is $\omega_J(T)$ times a torus character, and $\omega_{J^*}(P)\,\omega_J(T)=\frac{t_{11}}x\,\omega_{J^*}(T)\,\omega_J(P)$. Multiplying row $J$ by $x\,\omega_J(T)$ shows that $w=(\omega_J(P))_{J\in\link}\neq0$ lies in the kernel.
\end{proof}

\begin{proposition}\label{prop:rank1}
Let $E=\{2,\dots,m\}\cup\{2',\dots,n'\}$ and $\Theta=\diag((-1)^{\#(J\cap[m])})$. Under $J\mapsto J\setminus\{1'\}$, $\Theta Q\Theta=\varepsilon(\alpha_E)\iota(\beta_E)-\rho_1$ on $\wedge^{m-1}\C^E$, where $\varepsilon(v)=v\wedge\cdot$ and $\iota(\beta)$ is contraction with $\beta$, and $(\varepsilon\iota)^2=(\beta_E\cdot\alpha_E)\varepsilon\iota$ with $\beta_E\cdot\alpha_E=\rho_1-\kappa_1$. Hence $Q$ has eigenvalues $-\kappa_1$ and $-\rho_1$ with multiplicities $\binom{m+n-3}{m-2}$ and $\binom{m+n-3}{m-1}$ (understood as a single eigenvalue of multiplicity $N$ when $\rho_1=\kappa_1$).
\end{proposition}

\begin{proof}
Away from $1,1'$, $L=\alpha\beta^\top$, and the sign difference caused by $1'$ is corrected by $\Theta$; $D_{\alpha\beta^\top}=\varepsilon(\alpha)\iota(\beta)$. From $\iota\varepsilon+\varepsilon\iota=\beta\cdot\alpha$ and $\varepsilon^2=0$ we get $(\varepsilon\iota)^2=(\beta\cdot\alpha)\varepsilon\iota$, and the trace of $\varepsilon\iota$ on $\wedge^{m-1}\C^{m+n-2}$ is $(\beta\cdot\alpha)\binom{m+n-3}{m-2}$.
\end{proof}

In particular $Q$ is invertible, so the leading coefficient of $F$ is $\det Q\prod_{J\in\link}\omega_J(T)$, with $\det Q=\pm\kappa_1^{\binom{m+n-3}{m-2}}\rho_1^{\binom{m+n-3}{m-1}}$. Up to sign, $\omega_J(T)$ is the minor of $T$ on the rows $[m]\setminus J$ and the columns $J\cap\{1',\dots,n'\}$. As $J$ runs over $\link$, these are exactly the $N$ square submatrices containing the entry $t_{11}$, including $t_{11}$ itself. Since $F$ and $\tilde E_T$ have the same degree $N$ and the same roots for generic $T$, comparing leading coefficients shows that $F(x)$ equals $t_{11}(\det Q)\,\tilde E_T(x)$ up to a unit, leaving the product of the minors of size at least two through the corner as the leading coefficient of $\tilde E_T$, in agreement with Theorem~\ref{thm:content}.

\section{The other roots}\label{sec:other}

Kruithof's method and Sinkhorn's algorithm seek positive factors $u^{(1)},\dots,u^{(r)}$ such that $P(u)=T\circ(u^{(1)}\otimes\dots\otimes u^{(r)})$ has the prescribed margins. The other roots of $\det\Phi$ arise in the same way once the factors are allowed to be arbitrary nonzero complex numbers. Write $G=\{(\lambda_1\one,\dots,\lambda_r\one):\prod_k\lambda_k=1\}$ for the torus of rescalings that do not change $P(u)$, and consider the dual potential
\[
f(u)=\sum_{k=1}^r\sum_{i=1}^{n_k}\mu^{(k)}_i\log u^{(k)}_i-\sum_cP(u)_c
\]
on $(\C^*)^{n_1+\dots+n_r}$. The logarithms are multivalued, but $df$ is not: $u^{(k)}_i\,\partial f/\partial u^{(k)}_i=\mu^{(k)}_i-\sum_{c_k=i}P(u)_c$.

\begin{proposition}\label{prop:crit}\leavevmode
\begin{enumerate}
\item For every $T$, if $u^{(k)}\in(\C^*)^{n_k}$ are such that $P(u)$ has the prescribed margins, then $P(u)_\one$ is a root of $\det\Phi$, and the left kernel of $\Phi(P(u)_\one)$ contains the evaluation at $u^{(1)}\otimes\dots\otimes u^{(r)}$.
\item For generic $T$ there are exactly $N$ such complex solutions modulo $G$, all simple, and their corner entries are the roots of $\det\Phi$, counted with multiplicity. When $\tilde E_T$ is irreducible, these roots form a single Galois orbit over $\Q(T,\mu)$ (the Galois conjugates of $P^*_\one$ when $T$ and $\mu$ are positive).
\item The complex solutions are exactly the critical points of $f$, modulo $G$.
\item If $T$ and $\mu$ are positive and a solution $P$ is real, there are signs $s^{(k)}\in\{\pm1\}^{n_k}$ with $\operatorname{sign}(P_c)=\prod_ks^{(k)}_{c_k}$ for all $c$. Then $P$ is a \emph{positive} scaling, with the prescribed margins, of the sign-twisted tensor $T^s=T\circ(s^{(1)}\otimes\dots\otimes s^{(r)})$, and gives a critical point of
\[
f_s(a)=\sum_{k,i}\mu^{(k)}_ia^{(k)}_i-\sum_cT^s_c\,e^{a^{(1)}_{c_1}+\dots+a^{(r)}_{c_r}},\qquad a\in\R^{n_1+\dots+n_r}.
\]
For $s=\one$ (all signs positive), $f_s$ is strictly concave modulo $G$ and its unique critical point gives the limit. The twisted tensors $T^s$ have the same complex solutions as $T$, and hence the same roots.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The point $\xi=u^{(1)}\otimes\dots\otimes u^{(r)}$ lies in the torus of $\Sigma$, and $\ell_1,\dots,\ell_d$ and $\ell_{x}$ with $x=P(u)_\one$ vanish at $\xi$ by Lemma~\ref{lem:segre}. So $\operatorname{ev}_\xi\neq0$ lies in the left kernel of $\Phi(x)$, as in the proof of Theorem~\ref{thm:select}(2). (2) This is Theorem~\ref{thm:main} together with Lemma~\ref{lem:generic}; the roots of an irreducible polynomial are conjugate. (3) This follows from the formula for $df$. (4) If $P$ is real then so is the rank-one tensor $P/T=u^{(1)}\otimes\dots\otimes u^{(r)}$, so after a rescaling in $G$ every $u^{(k)}$ is real. Write $u^{(k)}=s^{(k)}e^{a^{(k)}}$ coordinatewise. For $s=\one$, $f_s$ is linear minus a positive combination of exponentials of the linear forms $a^{(1)}_{c_1}+\dots+a^{(r)}_{c_r}$, which vanish simultaneously only in the directions of $G$. Finally, $T^s\circ(u^{(1)}\otimes\dots\otimes u^{(r)})=T\circ\bigl((s^{(1)}u^{(1)})\otimes\dots\otimes(s^{(r)}u^{(r)})\bigr)$.
\end{proof}

Algebraically, the limit is on the same footing as the other complex solutions; only positivity selects it (Theorem~\ref{thm:select}). The number $N$ of complex solutions is the maximum likelihood degree of the scaled Segre variety~\cite{ABBGHHNRS}.

\section{Tensors with zero entries}\label{sec:zeros}

So far $T$ has been positive. Scaling problems with zero entries are common (structural zeros, sparse kernels), and the formulation of Section~\ref{sec:segre} still applies, but the determinant $R(x)$ vanishes identically: every entry $t_c$ divides the content of $R$ by Theorem~\ref{thm:content}, so if any entry vanishes then $R\equiv0$. In this section we identify the correct number of solutions and the correct eliminant, and relate the eliminant to the Sylvester matrix.

Let $S\subseteq[n_1]\times\dots\times[n_r]$ be the \emph{support}, with $\one\in S$, and let $t_c\neq0$ for $c\in S$ and $t_c=0$ otherwise. Let $A_S=\{e_c:c\in S\}$, a subset of the vertex set $A$ of $\Delta_{n_1-1}\times\dots\times\Delta_{n_r-1}$, let $Q_S=\operatorname{conv}(A_S)$, and let $X_S\subseteq\PP^{|S|-1}$ be the projective toric variety of $A_S$, the closure of the image of $u\mapsto(y_c)_{c\in S}$. We assume
\begin{itemize}
\item[(F)] $\dim Q_S=d$.
\end{itemize}
This is necessary for generic margins to be attainable, since the normalized margins of a tensor supported on $S$ lie in the affine span of $A_S$. Identify the affine span of $A$ with $\R^d$ by dropping the coordinate $i=1$ in each mode, so that $A$ becomes a set of $0/1$ vectors in $\Z^d$. Let $\operatorname{vol}(Q_S)$ be $d!$ times its Euclidean volume, let $L_S\subseteq\Z^d$ be the lattice generated by the differences of elements of $A_S$, and let $\iota(S)=[\Z^d:L_S]$, which is finite by (F). Put $N_S=\operatorname{vol}(Q_S)/\iota(S)$; for $S$ the whole box, $N_S=N$.

For a face $F$ of $Q_S$ let $f_F=\sum_{c\in S\cap F}t_c\prod_ju^{(j)}_{c_j}$, and let $\nabla_F$ be the set of coefficient vectors $(t_c)_{c\in S}$ for which $\{f_F=0\}$ has a singular point in the torus. The union of the $\nabla_F$ is contained in the zero set of the principal $A_S$-determinant $E_{A_S}$~\cite[Ch.~10]{GKZ}.

\begin{theorem}\label{thm:zeros-count}
Assume \textup{(F)}, and let the margins have common total $\tau\neq0$ and lie outside a proper Zariski-closed subset, which may depend on $t$. A solution is a tensor $P=T\circ(u^{(1)}\otimes\dots\otimes u^{(r)})$ with the prescribed margins and all scaling factors nonzero.
\begin{enumerate}
\item[(a)] If $(t_c)_{c\in S}$ lies in no $\nabla_F$ for any face $F$ of $Q_S$ (including $Q_S$ itself)---which holds for generic $t$---the scaling equations have exactly $N_S=\operatorname{vol}(Q_S)/\iota(S)$ solutions $P$, all simple, and each comes from exactly $\iota(S)$ classes of scaling vectors $u$ modulo $u^{(k)}\mapsto\lambda_ku^{(k)}$ ($\prod_k\lambda_k=1$).
\item[(b)] If $t\in\nabla_F$ for some face $F$, there are fewer than $N_S$ solutions.
\end{enumerate}
\end{theorem}

\begin{proof}
Normalize the scaling vectors by $u^{(k)}_1=1$ for every $k$; on the torus this fixes the gauge and the overall scale of $y$, which the forms and the solution $P=\frac{\tau}{\sigma(y)}T\circ y$ do not see. The remaining coordinates $z=(u^{(k)}_i)_{i\ge2}\in(\C^*)^d$ give $y_c=z^{a_c}$, where $a_c\in\{0,1\}^d$ is the point $e_c$ in the coordinates above, and $a_\one=0$. Each $\ell_{k,i}=\sum_{c\in S}\bigl(\delta_{c_k,i}-\mu^{(k)}_i/\tau\bigr)t_cz^{a_c}$ is then a Laurent polynomial whose coefficients are all nonzero once $\mu^{(k)}_i\notin\{0,\tau\}$, so all $d$ of them have Newton polytope $Q_S$, with mixed volume $d!\operatorname{vol}_d(Q_S)=\operatorname{vol}(Q_S)$. By Lemma~\ref{lem:segre}, the solutions are the common zeros $z\in(\C^*)^d$ with $\sigma(z)\neq0$.

By Bernstein's theorem~\cite[Thm.~B]{Bernstein}, the number of common zeros in $(\C^*)^d$, counted with multiplicity, equals the mixed volume if and only if there is no $w\neq0$ for which the initial system $\operatorname{in}_w\ell_1=\dots=\operatorname{in}_w\ell_d=0$ has a zero in $(\C^*)^d$; otherwise there are fewer isolated zeros. For $w\neq0$ the initial forms are the forms of the subtensor on $S\cap F$, where $F$ is the proper face of $Q_S$ on which $w$ is minimal. Let $z$ be a torus zero of them, and let $M_F(z)$ and $\sigma_F(z)$ be the margins and the total of $(t_cz^{a_c})_{c\in S\cap F}$. If $\sigma_F(z)\neq0$, then $\tau M_F(z)/\sigma_F(z)=\mu$; the left side is an affine combination of the $\tau e_c$, $c\in S\cap F$, so it lies in an affine subspace of dimension $\dim F<d$ of the $d$-dimensional affine span of $Q_S$, and avoiding these finitely many proper affine subspaces excludes this case. If $\sigma_F(z)=0$, then $M_F(z)=0$, that is, $u^{(k)}_i\,\partial f_F/\partial u^{(k)}_i=0$ for all $k,i$ at a torus point; since $f_F$ is multilinear, the Euler relations give $f_F=0$ there as well, so $t\in\nabla_F$. Hence, if $t$ lies in no $\nabla_F$ with $F$ proper, there are exactly $\operatorname{vol}(Q_S)$ common torus zeros counted with multiplicity, and if $t\in\nabla_F$ for a proper face, fewer isolated ones.

A common torus zero with $\sigma(z)=0$ has all margins $M(z)=0$, and the same Euler argument gives $t\in\nabla_{Q_S}$. So if $t\notin\nabla_{Q_S}$, every common zero is a solution, whereas if $t\in\nabla_{Q_S}$, at least one common zero is not. For generic margins the solutions are simple: the map $z\mapsto\tau M(z)/\sigma(z)$ from the torus to the affine span of $Q_S$ has finite nonempty generic fibers by the count above, so it is dominant, and its generic fibers are reduced.

Finally, $z$ and $z'$ give the same $P$ if and only if $z^{a_c}=z'^{a_c}$ for all $c\in S$, that is, $z'/z$ lies in the kernel of the homomorphism $(\C^*)^d\to(\C^*)^S$, $\kappa\mapsto(\kappa^{a_c})_c$. Since $a_\one=0$, the exponents $a_c$ generate $L_S$, and the kernel is $\operatorname{Hom}(\Z^d/L_S,\C^*)$, of order $\iota(S)$. This kernel preserves the common zeros, since the forms depend on $z$ only through the $z^{a_c}$, and acts freely on them by translation. So each solution comes from exactly $\iota(S)$ zeros, and there are $\operatorname{vol}(Q_S)/\iota(S)$ solutions.
\end{proof}

For $S$ the whole box, $Q_S$ is the product of simplices, $N_S=N$, and the condition on $t$ holds when $E_A(T)\neq0$, recovering Lemma~\ref{lem:generic} and Theorem~\ref{thm:lead}. The scaling equations are the likelihood equations of the scaled toric model $X_{S,T}$~\cite{ABBGHHNRS}, so $N_S$ is its maximum likelihood degree for generic $t$; by~\cite[Thm.~13]{ABBGHHNRS} this is $\deg X_S$, and the maximum likelihood degree drops exactly on the zero set of the principal $A_S$-determinant.

\begin{theorem}\label{thm:zeros-elim}
Under the hypotheses of Theorem~\ref{thm:zeros-count}\textup{(a)}, let $R_S(x)=\Res_{X_S}(\ell_1,\dots,\ell_d,\ell_x)$ be the resultant on $X_S$ of the $d+1$ forms, which are linear in the coordinates $y_c$, $c\in S$. Then
\[
R_S(x)=C\prod_{P}\bigl(x-P_\one\bigr),
\]
the product over the $N_S$ solutions, with $C\neq0$ independent of $x$.
\end{theorem}

\begin{proof}
$R_S$ vanishes exactly when the forms have a common zero on $X_S$~\cite[Ch.~8]{GKZ} and has degree $\deg X_S=N_S$ in the coefficients of $\ell_x$~\cite[Ch.~8]{GKZ}. By the proof of Theorem~\ref{thm:zeros-count}, for each $x$ the common zeros are the solutions with corner entry $x$: points with $\sigma\neq0$ off the dense orbit are excluded by the choice of margins, and points with $\sigma=0$ do not exist since $t$ lies in no $\nabla_F$. In particular the coefficient of $x^{N_S}$, which is $\pm\tau^{-N_S}\Res_{X_S}(\ell_1,\dots,\ell_d,\sigma)$, is nonzero. For the multiplicities, choose coordinates $w$ on the torus $\operatorname{Hom}(L_S,\C^*)$, so that $y_c=w^{b_c}$ with the $b_c$ generating $\Z^d$; in these coordinates the common torus zeros of the forms are in bijection with the solutions, and the Poisson formula~\cite[Thm.~1.1]{DS} gives multiplicity one at each simple solution, as in the proof of Theorem~\ref{thm:main}.
\end{proof}

The Sylvester matrix $\Phi(x)$ of Section~\ref{sec:main}, built from the same forms with $t_c=0$ off $S$, no longer has a nonzero determinant. Let
\[
B=\{y\in\Sigma: y_c=0\text{ for all }c\in S\},
\]
the union of the products $\PP^{J_1}\times\dots\times\PP^{J_r}$ of coordinate subspaces over the maximal tuples $(J_1,\dots,J_r)$ of nonempty subsets $J_k\subseteq[n_k]$ with $(J_1\times\dots\times J_r)\cap S=\emptyset$, and let $h_B(m)$ be the number of monomials of multidegree $m$ that do not vanish identically on $B$.

\begin{proposition}\label{prop:zeros-pencil}
\leavevmode
\begin{enumerate}
\item[(a)] If $S$ is not the whole box, $\det\Phi(x)=0$ for every $x$.
\item[(b)] For every $x$ the left kernel of $\Phi(x)$ contains the evaluations $h\mapsto h(y)$, $y\in B$, which span a space $W_B$ of dimension $h_B(m)$.
\item[(c)] If $P$ is a solution with scaling vector $\xi\in\Sigma^\circ$, the evaluation at $\xi$ lies in the left kernel of $\Phi(P_\one)$ and not in $W_B$. Hence $\operatorname{corank}\Phi(P_\one)\geq h_B(m)+1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $c_0\notin S$ the point $y=e_{c_0}$, that is, $u^{(k)}=e_{(c_0)_k}$ for all $k$, lies in $B$, and every form vanishes there because its coefficients are supported on $S$. So the forms have a common zero on $\Sigma$, and $\det\Phi=\pm\Res_\Sigma=0$ by Theorem~\ref{thm:main}.
(b) As in Corollary~\ref{cor:pencil}, the evaluation at $y$ applied to $\sum_sg_s\ell_s+g_x\ell_x$ gives $\sum_sg_s(y)\ell_s(y)+g_x(y)\ell_x(y)=0$, since every form vanishes on $B$. The evaluations at points of $B$ span the annihilator in $S(m)^*$ of the multidegree-$m$ part of the ideal of $B$; since this ideal is generated by monomials, the dimension is $h_B(m)$.
(c) The first claim is Corollary~\ref{cor:pencil}. Every component of $B$ misses the corner cell $\one\in S$, so for each component some $J_k$ omits the index $1$, and the monomial $\prod_k(u^{(k)}_1)^{m_k}$ vanishes on $B$ but not at $\xi$.
\end{proof}

The rows of $\Phi(x)$ indexed by the $h_B(m)$ monomials that do not vanish on $B$ are zero, since every column of $\Phi$ is a combination of monomials divisible by some $y_c$, $c\in S$, and these vanish on $B$. An upper bound comes from Theorem~\ref{thm:content}. Let $S^c$ be the complement of $S$, fix generic $s\in(\C^*)^{S^c}$, let $T_\varepsilon$ agree with $T$ on $S$ and equal $\varepsilon s$ on $S^c$, and let $\Phi_\varepsilon(x)$ be the corresponding Sylvester matrix, so that $\Phi_0=\Phi$.

\begin{proposition}\label{prop:zeros-squeeze}
For every $x$,
\[
h_B(m)\;\le\;\operatorname{corank}\Phi(x)\;\le\;\operatorname{ord}_{\varepsilon=0}\det\Phi_\varepsilon(x)
=\sum_{F\not\ni\one}\operatorname{ord}_{\varepsilon=0}\Disc_F(T_\varepsilon)+\operatorname{ord}_{\varepsilon=0}\tilde E_{T_\varepsilon}(x),
\]
the sum over the faces of the box not containing the corner.
\end{proposition}

\begin{proof}
The first inequality is Proposition~\ref{prop:zeros-pencil}(b). If $\Phi_0$ has corank $k$, choose invertible $U,V$ with $U\Phi_0V=\diag(I,0_k)$; then the last $k$ rows of $U\Phi_\varepsilon V$ are $O(\varepsilon)$, so $\det\Phi_\varepsilon$ vanishes to order at least $k$. The equality is Theorem~\ref{thm:content} applied to $T_\varepsilon$ (with $\operatorname{ord}t_\one=0$).
\end{proof}

\begin{corollary}\label{cor:zeros-one}
Let $T$ be generic among the tensors whose only zero entry is $t_{c_0}$, $c_0\neq\one$. Then $\operatorname{corank}\Phi(x)=1=h_B(m)$ for all $x$ with $\tilde E_{T}(x)\neq0$, where $\tilde E_T$ here denotes the specialization at $t_{c_0}=0$ of the primitive eliminant of Theorem~\ref{thm:content}; in particular, this holds for all but finitely many $x$.
\end{corollary}

\begin{proof}
Here $B=\{e_{c_0}\}$ and $h_B(m)=1$. In Proposition~\ref{prop:zeros-squeeze}, the vertex $\{c_0\}$ contributes $\operatorname{ord}\varepsilon s_{c_0}=1$. Every other $\Disc_F$ with $F\not\ni\one$ is irreducible and not associate to $t_{c_0}$, so its restriction to $t_{c_0}=0$ is a nonzero polynomial, nonzero at generic $T$. The polynomial $\tilde E$ is primitive over $\C[T]$, hence not divisible by $t_{c_0}$, so its specialization is a nonzero polynomial in $x$ for generic $T$, and it is nonzero at the given $x$ by assumption.
\end{proof}

For several zero entries the same count gives $\operatorname{corank}\Phi(x)=h_B(m)$ whenever the right-hand side of Proposition~\ref{prop:zeros-squeeze} equals $h_B(m)$. For matrices the order of a minor is the minimal number of zero cells in a term of its expansion, an assignment problem. This closes the squeeze in most small cases, but not in all: for a $3\times3$ matrix with zeros at $(2,3),(3,2),(3,3)$ the right-hand side is $6$, while $h_B(m)=5$ and, numerically, $\operatorname{corank}\Phi=5$.

\begin{conjecture}\label{conj:zeros-corank}
Under the hypotheses of Theorem~\ref{thm:zeros-count}\textup{(a)}, $\operatorname{corank}\Phi(x)=h_B(m)$ for all but finitely many $x$, and the greatest common divisor of the maximal nonvanishing minors of $\Phi(x)$ is $c\,R_S(x)^{\iota(S)}$ with $c\neq0$. In particular the finite eigenvalues of the singular pencil $\Phi(x)$ are exactly the corner entries $P_\one$ of the solutions.
\end{conjecture}

Granting the conjecture, $R_S(x)^{\iota(S)}$ is, up to a constant, the determinant of the regular part of $\Phi(x)$, and the corner entries can be computed from $\Phi$ by a rank-completing perturbation~\cite{HMP}.

\begin{remark}[Computation]\label{rem:zeros-computation}
For each of the sixteen supports listed below we take one random integer tensor $T$ supported on $S$ and integer margins, and work modulo the prime $p=1073741789$. The rank of $\Phi(x)$ at a random $x$ modulo $p$ equals $(d+1)N-h_B(m)$. Since rank can only drop under reduction modulo $p$ and under specialization, and Proposition~\ref{prop:zeros-pencil}(b) bounds it above, the corank is $h_B(m)$ for generic $T$ supported on $S$ and generic margins, which proves the first part of Conjecture~\ref{conj:zeros-corank} for generic data with these supports. Every determinant $\det(W\Phi(x)V)$, with $W,V$ of the appropriate sizes, is a linear combination of maximal minors of $\Phi(x)$ of size $\operatorname{rank}\Phi(x)$, so the greatest common divisor of three such determinants with random $W,V$ is a multiple of the greatest common divisor $D(x)$ of these maximal minors. Modulo $p$, this greatest common divisor equals $G^{\iota(S)}$, where $G$ is the eliminant of the corner entry, computed independently by Gr\"obner bases over $\mathbb F_p$ with all scaling factors and the total required to be nonzero. Together with Proposition~\ref{prop:zeros-pencil}(c), this confirms the second part for these data modulo $p$, with high probability in the choice of $W$ and $V$. The supports are: for $3\times3$ matrices, the zero sets $\{33\}$, $\{23\}$, $\{23,32\}$, $\{22,33\}$, $\{32,33\}$, $\{23,32,33\}$; $\{23\}$ for $2\times3$; $\{23,24\}$ for $2\times4$; $\{44\}$ and $\{22,33,44\}$ for $4\times4$; for $2\times2\times2$ tensors, $\{222\}$, $\{222,212\}$, $\{122,212,221\}$, $\{122,212,221,112\}$, $\{211,121,112,222\}$; and $\{223\}$ for $2\times2\times3$.
\end{remark}

For example, for a $3\times3$ matrix with $t_{32}=t_{33}=0$ we have $\operatorname{vol}(Q_S)=3$, so there are three solutions instead of six, while $B=\{e_3\}\times\PP^{\{2,3\}}$ gives $h_B(1,3)=4$, and the two bounds of Proposition~\ref{prop:zeros-squeeze} agree, so that $\operatorname{corank}\Phi(x)=4$ for generic $T$ and all but finitely many $x$. In particular, the corank is not the number $N-N_S$ of lost solutions. For the $2\times2\times2$ tensor supported on the four cells with an even number of indices equal to $2$, $\iota(S)=2$ and there is a single solution, a double eigenvalue of the regular part.

\section{Remarks}

\begin{remark}[Higher marginals]
Iterative proportional fitting with prescribed marginals of higher order (a hierarchical log-linear model with configuration $A'$) has the same structure: the margin conditions are linear in $y$, and $y$ ranges over the toric variety $X_{A'}$. The corner entry of the limit is then a root of the $A'$-resultant of the margin forms and $\ell_x$, which is the Chow form of $X_{A'}$ evaluated at the margin space and has degree at most $\deg X_{A'}$ in $x$. In the Segre case, Sturmfels and Zelevinsky~\cite{SZ} make this a single determinant. In general one needs Macaulay-type quotient formulas for sparse resultants~\cite{DAndrea02}.
\end{remark}

\begin{remark}[Open questions]
For matrices, the diagonal form of Theorem~\ref{thm:fang} separates the dependence on $T$ (Pl\"ucker coordinates) from the dependence on the margins (the operator $Q$). It would be interesting to find a basis with the same property for tensors. The irreducibility of $\tilde E_T$ in every format (equivalently, by Theorem~\ref{thm:content}, whether the corner entries $x_\xi$ of the $N$ generic complex solutions are distinct) and the Galois group of $\tilde E_T$ over $\Q(T,\mu)$ are also open, as is Conjecture~\ref{conj:zeros-corank} for tensors with zero entries.
\end{remark}

\appendix
\section{Examples}\label{app:examples}

We illustrate Theorem~\ref{thm:select} and Proposition~\ref{prop:crit}, and, in Example~\ref{ex:zeros}, the results of Section~\ref{sec:zeros}. The corner entry of every positive scaled tensor with margins $\mu^{(k)}$ lies in $I=(0,\min_k\mu^{(k)}_1)$ (since the entries are positive and the slice sums through the corner equal $\mu^{(k)}_1$). In Examples~\ref{ex:rw}--\ref{ex:44}, $\tilde E_T$ has several roots in $I$. For each real root $x$ we list the sign vectors $s^{(1)},\dots,s^{(r)}$ of the real solution with corner entry $x$ (Proposition~\ref{prop:crit}(4)), normalized by $s^{(k)}_1=+$ for $k\geq2$. By Theorem~\ref{thm:select}, the corner entry of the limit is the unique root whose sign vectors are all positive. Polynomials printed in full are normalized as in Theorem~\ref{thm:content}. Numerical values are rounded to the digits shown.

\begin{example}\label{ex:rw}
Let
\[
T=\begin{pmatrix}3&9&1\\3&2&9\\5&3&4\end{pmatrix},\qquad\rho=\kappa=(1,1,1),
\]
as in~\cite[Example~1]{RW}. Then $N=6$, $I=(0,1)$, and
\begin{multline*}
\tilde E_T(x)=30354912\,x^6-17851428\,x^5-68393079\,x^4-10189476\,x^3\\
+17082657\,x^2+1162026\,x-997272,
\end{multline*}
which is the polynomial given by~\cite[Theorem~3]{RW} for this $T$. The leading coefficient is $(-21)\cdot24\cdot(-36)\cdot7\cdot239$, the product of $\det T$ and the four $2\times2$ minors containing $t_{11}$. The constant term is $t_{11}^5\rho_1^3\kappa_1^3\cdot t_{22}t_{23}t_{32}t_{33}\cdot(t_{22}t_{33}-t_{23}t_{32}) =3^5\cdot216\cdot(-19)$. The polynomial is irreducible over $\Q$, and its roots are
\begin{center}
\begin{tabular}{rll}
\toprule
$x$ & $s^{(1)}$ & $s^{(2)}$\\
\midrule
$-0.7859741748$ & $(-,+,+)$ & $(+,-,+)$\\
$-0.7765360630$ & $(-,-,+)$ & $(+,-,-)$\\
$-0.3038869398$ & $(-,-,+)$ & $(+,-,-)$\\
$0.2766771162$ & $(+,+,+)$ & $(+,+,+)$\\
$0.3503294291$ & $(+,-,+)$ & $(+,+,-)$\\
$1.827480889$ & $(+,-,-)$ & $(+,+,-)$\\
\bottomrule
\end{tabular}
\end{center}
Two roots lie in $I$, and only one has all sign vectors positive. By Theorem~\ref{thm:select}, $P^*_{11}=0.2766771162$, as computed in~\cite{RW}, and the left null vector of $\Phi(P^*_{11})$ gives the whole limit (Corollary~\ref{cor:pencil}):
\[
P^*=\begin{pmatrix}0.27668&0.64805&0.07528\\0.25194&0.13114&0.61692\\0.47138&0.22082&0.30780\end{pmatrix}.
\]
\end{example}

\begin{example}\label{ex:223}
Let $T$ be the $2\times2\times3$ tensor with slices
\[
\bigl(t_{1jk}\bigr)=\begin{pmatrix}4&3&8\\1&6&4\end{pmatrix},\qquad\bigl(t_{2jk}\bigr)=\begin{pmatrix}7&9&6\\9&5&4\end{pmatrix},
\]
and let $\mu^{(1)}=(9,15)$, $\mu^{(2)}=(7,17)$, $\mu^{(3)}=(7,7,10)$. Then $N=12$ and $I=(0,7)$. The four nonreal roots of $\tilde E_T$ are
\[
-10.41457216\pm12.96393243\,i,\qquad 2.276903026\pm9.430689749\,i;
\]
by Proposition~\ref{prop:crit} they are the corner entries of solutions with nonreal scaling factors. The real roots are
\begin{center}
\begin{tabular}{rlll}
\toprule
$x$ & $s^{(1)}$ & $s^{(2)}$ & $s^{(3)}$\\
\midrule
$-14.79904486$ & $(-,-)$ & $(+,-)$ & $(+,+,-)$\\
$0.2885708706$ & $(+,-)$ & $(+,-)$ & $(+,-,+)$\\
$0.5554305597$ & $(+,-)$ & $(+,-)$ & $(+,-,+)$\\
$0.5715181134$ & $(+,+)$ & $(+,+)$ & $(+,+,+)$\\
$1.058504652$ & $(+,-)$ & $(+,-)$ & $(+,-,+)$\\
$1.751282005$ & $(+,-)$ & $(+,-)$ & $(+,-,+)$\\
$10.20633540$ & $(+,-)$ & $(+,-)$ & $(+,-,+)$\\
$13.98321693$ & $(+,-)$ & $(+,-)$ & $(+,-,-)$\\
\bottomrule
\end{tabular}
\end{center}
Five roots lie in $I$, and only one has all sign vectors positive. Hence $P^*_{111}=0.5715181134$.
\end{example}

\begin{example}\label{ex:44}
Let
\[
T=\begin{pmatrix}8&2&9&7\\9&1&4&2\\3&7&4&5\\2&6&9&9\end{pmatrix},\qquad\rho=(2,12,4,6),\qquad\kappa=(1,15,2,6).
\]
Then $N=\binom{6}{3}=20$ and $I=(0,1)$. The polynomial $\tilde E_T$ is irreducible over $\Q$; we omit its coefficients. Two of its roots are not real, namely $-0.7139207340\pm0.2868301405\,i$. Of the eighteen real roots, seven are negative, four are greater than $1$, and seven lie in $I$, of which only one has all sign vectors positive:
\begin{center}
\begin{tabular}{rll}
\toprule
$x$ & $s^{(1)}$ & $s^{(2)}$\\
\midrule
$0.01731304145$ & $(+,+,-,-)$ & $(+,-,+,+)$\\
$0.04413940135$ & $(+,+,-,+)$ & $(+,-,+,+)$\\
$0.05702300275$ & $(+,+,+,+)$ & $(+,+,+,+)$\\
$0.09535084645$ & $(+,+,-,-)$ & $(+,-,+,-)$\\
$0.2014801225$ & $(+,+,-,+)$ & $(+,-,+,-)$\\
$0.2743580597$ & $(+,+,+,-)$ & $(+,+,+,-)$\\
$0.7484409356$ & $(+,+,-,+)$ & $(+,-,+,-)$\\
\bottomrule
\end{tabular}
\end{center}
Hence $P^*_{11}=0.05702300275$.
\end{example}

\begin{example}\label{ex:degenerate}
Let $T$ be the $2\times2\times2$ tensor with $t_{ijk}=4(i-1)+2(j-1)+k$, that is, with slices
\[
\bigl(t_{1jk}\bigr)=\begin{pmatrix}1&2\\3&4\end{pmatrix},\qquad\bigl(t_{2jk}\bigr)=\begin{pmatrix}5&6\\7&8\end{pmatrix},
\]
and let $\mu^{(1)}=(1,3)$, $\mu^{(2)}=(2,2)$, $\mu^{(3)}=(3,1)$. The $2\times2$ minors of $T$ are nonzero, but its hyperdeterminant vanishes, as it does for every $2\times2\times2$ tensor whose entries are affine functions of the indices. Hence the $x^N$ coefficient in Theorem~\ref{thm:content} vanishes, so $\deg\tilde E_T$ drops from $6$ to $5$:
\[
\tilde E_T(x)=-8192\,x^5-142272\,x^4-780288\,x^3-1686368\,x^2-1085952\,x+387072,
\]
which is irreducible over $\Q$. Its constant term is $t_{111}^5(1\cdot2\cdot3)^2\cdot t_{122}t_{212}t_{221}\cdot t_{222}^2=1\cdot36\cdot168\cdot64$, as in Theorem~\ref{thm:content}. Its roots are real and simple:
\begin{center}
\begin{tabular}{rlll}
\toprule
$x$ & $s^{(1)}$ & $s^{(2)}$ & $s^{(3)}$\\
\midrule
$-9.395305470$ & $(-,+)$ & $(+,-)$ & $(+,-)$\\
$-3.082353684$ & $(-,+)$ & $(+,-)$ & $(+,+)$\\
$-2.773617481$ & $(-,+)$ & $(+,+)$ & $(+,-)$\\
$-2.364676371$ & $(-,-)$ & $(+,-)$ & $(+,-)$\\
$0.2487655058$ & $(+,+)$ & $(+,+)$ & $(+,+)$\\
\bottomrule
\end{tabular}
\end{center}
Hence $P^*_{111}=0.2487655058$.
\end{example}

\begin{example}\label{ex:zeros}
Let $T$ be the matrix of Example~\ref{ex:rw} with $t_{23}=t_{32}=0$, and keep $\rho=\kappa=(1,1,1)$:
\[
T=\begin{pmatrix}3&9&1\\3&2&0\\5&0&4\end{pmatrix}.
\]
Here $\operatorname{vol}(Q_S)=4$ and $\iota(S)=1$, so Theorem~\ref{thm:zeros-count} predicts $N_S=4$ solutions instead of $N=6$, and there are four. The eliminant of Theorem~\ref{thm:zeros-elim}, with coprime integer coefficients, is
\[
R_S(x)=2303\,x^4+777\,x^3-2724\,x^2-1152\,x+288,
\]
which is irreducible over $\Q$. Its nonreal roots are $-0.7999871799\pm0.0525352130\,i$, and its real roots are
\begin{center}
\begin{tabular}{rll}
\toprule
$x$ & $s^{(1)}$ & $s^{(2)}$\\
\midrule
$0.1796661932$ & $(+,+,+)$ & $(+,+,+)$\\
$1.082922148$ & $(+,+,-)$ & $(+,+,-)$\\
\bottomrule
\end{tabular}
\end{center}
so $P^*_{11}=0.1796661932$, and
\[
P^*=\begin{pmatrix}0.17967&0.58161&0.23873\\0.58161&0.41839&0\\0.23873&0&0.76127\end{pmatrix}.
\]
The Sylvester matrix $\Phi(x)$ has size $30$ and vanishing determinant. The base locus $B$ consists of the two points $e_2\otimes e_3$ and $e_3\otimes e_2$, so $h_B(1,3)=2$, and $\Phi(7/11)$ has rank $28$. For three random integer matrices $W$ of size $28\times30$ and $V$ of size $30\times28$, each $\det\bigl(W\Phi(x)V\bigr)$ has degree $6$, and their greatest common divisor is $R_S(x)$ up to a constant, as Conjecture~\ref{conj:zeros-corank} predicts.
\end{example}

\section*{Acknowledgments}
The author expresses gratitude for the contributions of Claude Opus 5.5.


\begin{thebibliography}{99}
\bibitem{ABBGHHNRS} C.~Am\'endola, N.~Bliss, I.~Burke, C.~Gibbons, M.~Helmer, S.~Ho\c{s}ten, E.~Nash, J.~Rodriguez, D.~Smolkin, \emph{The maximum likelihood degree of toric varieties}, J.\ Symbolic Comput.\ 92 (2019) 222--242, \href{https://doi.org/10.1016/j.jsc.2018.04.016}{doi:10.1016/j.jsc.2018.04.016}.
\bibitem{Bernstein} D.~N.~Bernshtein, \emph{The number of roots of a system of equations}, Funct.\ Anal.\ Appl.\ 9 (1975) 183--185, \href{https://doi.org/10.1007/BF01075595}{doi:10.1007/BF01075595}.
\bibitem{DAndrea02} C.~D'Andrea, \emph{Macaulay style formulas for sparse resultants}, Trans.\ Amer.\ Math.\ Soc.\ 354 (2002) 2595--2629, \href{https://doi.org/10.1090/S0002-9947-02-02910-0}{doi:10.1090/S0002-9947-02-02910-0}.
\bibitem{DS} C.~D'Andrea, M.~Sombra, \emph{A Poisson formula for the sparse resultant}, Proc.\ Lond.\ Math.\ Soc.\ (3) 110 (2015) 932--964, \href{https://doi.org/10.1112/plms/pdu069}{doi:10.1112/plms/pdu069}.
\bibitem{Fang25} M.~C.~Fang, \emph{Closed form of a generalized Sinkhorn limit}, \href{https://arxiv.org/abs/2506.06338}{arXiv:2506.06338} (2025).
\bibitem{Fang26} M.~C.~Fang, \emph{The eliminant of the generalized Sinkhorn limit: a resolution of the Rowland--Wu conjectures}, preprint, Zenodo, \href{https://doi.org/10.5281/zenodo.22864938}{doi:10.5281/zenodo.22864938} (2026).
\bibitem{FranklinLorenz} J.~Franklin, J.~Lorenz, \emph{On the scaling of multidimensional matrices}, Linear Algebra Appl.\ 114/115 (1989) 717--735, \href{https://doi.org/10.1016/0024-3795(89)90490-4}{doi:10.1016/0024-3795(89)90490-4}.
\bibitem{GKZ} I.~M.~Gelfand, M.~M.~Kapranov, A.~V.~Zelevinsky, \emph{Discriminants, Resultants, and Multidimensional Determinants}, Birkh\"auser, Boston, 1994.
\bibitem{HMP} M.~E.~Hochstenbach, C.~Mehl, B.~Plestenjak, \emph{Solving singular generalized eigenvalue problems by a rank-completing perturbation}, SIAM J.\ Matrix Anal.\ Appl.\ 40 (2019) 1022--1046, \href{https://doi.org/10.1137/18M1188628}{doi:10.1137/18M1188628}.
\bibitem{Kruithof} J.~Kruithof, \emph{Telefoonverkeersrekening}, De Ingenieur 52 (1937) E15--E25.
\bibitem{Nathanson} M.~B.~Nathanson, \emph{Alternate minimization and doubly stochastic matrices}, Integers 20A (2020), \#A10, \href{https://doi.org/10.5281/zenodo.10657507}{doi:10.5281/zenodo.10657507}.
\bibitem{RW} E.~Rowland, J.~Wu, \emph{The entries of the Sinkhorn limit of an $m\times n$ matrix}, \href{https://arxiv.org/abs/2409.02789}{arXiv:2409.02789} (2024).
\bibitem{Sinkhorn} R.~Sinkhorn, \emph{Diagonal equivalence to matrices with prescribed row and column sums}, Amer.\ Math.\ Monthly 74 (1967) 402--405.
\bibitem{SZ} B.~Sturmfels, A.~Zelevinsky, \emph{Multigraded resultants of Sylvester type}, J.\ Algebra 163 (1994) 115--127, \href{https://doi.org/10.1006/jabr.1994.1007}{doi:10.1006/jabr.1994.1007}.
\end{thebibliography}
\end{document}